\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,top=1.04in,bottom=1.06in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\definecolor{ink}{RGB}{18,68,101}
\definecolor{sea}{RGB}{0,111,109}
\hypersetup{pdftitle={A lower bound of 15 for charged-ray weight in trimodular integer programming},
 pdfauthor={Nassim Dehouche},pdfsubject={Integer programming and bounded subdeterminants}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A lower bound of 15 for charged-ray weight\\[3pt]
in trimodular integer programming\par}
\vspace{13pt}
{\large Nassim Dehouche\par}
\vspace{4pt}
{\small Mahidol University International College, Mahidol University\\
Salaya 73170, Thailand\par}
\vspace{7pt}
{\small 28 December 2026}
\end{center}

\begin{abstract}
Bodine and Kerger ask for the smallest integer constant bounding the
weight of charged extreme rays in their algorithm for trimodular integer
programming. We prove that this constant is at least $15$, even for the
nonnegative orthant. Our construction uses the unsigned incidence matrix
of $K_7$ shifted by a constant matrix. For arbitrary signed repetitions
of its seven column types and arbitrary nonnegative costs, we determine
the exact region of attainable weights above $14$ as a function of the
weight on negative copies. The supremum is $130/9$ and is not attained.
Every point in this region can be realized in dimension $16$. No smaller
dimension suffices within the family, and the signed multiplicities in
dimension $16$ are unique up to relabelling. We give a graph-theoretic
proof of the minor bound and supply a Lean formalization of the sharp
constant, the multiplicity result and the orthant lower bound.
\end{abstract}

\section{Introduction}

For an integral constraint matrix of full column rank, let $\Delta$ be the
largest absolute value of a maximal minor. The case $\Delta=1$ gives
integral vertices for integral right-hand sides. Artmann, Weismantel
and Zenklusen~\cite{AWZ} gave a strongly polynomial algorithm for
$\Delta\le 2$. Bodine and Kerger~\cite{BK} extended this result to
$\Delta\le 3$. A quantitative question in the latter algorithm concerns
the total weight carried by certain extreme rays of a cone at a fractional
vertex. The proof of finiteness uses a Ramsey argument and gives no
explicit upper bound. The constant enters the exponent of an enumeration
step, and the authors ask for its smallest possible value
\cite[Section~1.3]{BK}.

\begin{theorem}\label{thm:main}
Every real bound on charged-ray weight under the hypotheses of
\cite[Theorem~1.3]{BK} is at least $130/9$. In particular, the integer
constant $R$ in that theorem satisfies $R\ge 15$. Both conclusions hold
already for $D=I_{16}$.
\end{theorem}

The construction separates two quantities. The rows controlling
feasibility see the \emph{difference} between the masses placed on a
column and its negative. The charged weight counts their \emph{sum}.
Fourteen positive coordinates can be filled to capacity. Adding a
positive and a negative copy of the same column then increases the
weight without changing any of the row values. The question is how
much cancellation is possible when every eligible integer point must
cost more than one.

We resolve this question for the family generated by the seven
columns of a shifted incidence matrix. The decisive integer selections
have sizes one and eight. Together they constrain the prices of all
copies, even when the number of copies is unbounded. This yields both
the sharp weight bound for the family and a description of all pairs
of positive and negative masses above weight fourteen.

\newpage
\subsection{The weight problem}

In \cite[Theorem~1.3]{BK}, $D$ is integral and contains the rows of
$I_n$, and $F$ has $n$ columns and at least one row. Every square minor
of the stacked matrix $\left(\begin{smallmatrix}D\\ F\end{smallmatrix}\right)$ has absolute value at most one.
The rows of $3F$ are integral with a common nonzero reduction
$\gamma\in(\Z/3\Z)^{1\times n}$. Put
\[
 K=\{y\in\R^n:Dy\ge 0\},\qquad
 Q=\{y\in\R^n:0\le Dy\le\one,\ -\tfrac13\one\le Fy\le\tfrac23\one\}.
\]
A primitive integral generator $r$ of an extreme ray of $K$ is
\emph{charged} if $\gamma r\ne 0$ modulo three. A linear form $L$
nonnegative on $K$ and a point $z\in Q$ are admissible if
\begin{equation}\label{eq:gap}
 Lz\le 2,\qquad
 Ly>1\quad\text{for every }y\in Q\cap\Z^n
              \text{ with }\gamma y=2\pmod 3.
\end{equation}
We call these integer points \emph{targets}. For a decomposition
$z=\sum_r\lambda_r r$ with $\lambda_r\ge0$, the quantity to be bounded
is $\sum_{r:\,\gamma r\ne0}\lambda_r$. The bound must hold for every
such decomposition.

In this paper $D=I_n$. Hence $K=\R^n_+$, the primitive generators are
the coordinate vectors, and $L$ is a vector of nonnegative prices.
All our columns have nonzero charge. Collecting equal rays in any
decomposition therefore gives charged weight $W=\sum_j z_j$.
The integer points of $Q$ are binary.

\subsection{The seven column types}

Write $V=\{1,\ldots,7\}$ and $E=\binom V2$. The base matrix is
\begin{equation}\label{eq:base}
 H_{ei}=\frac13-\one_{\{i\in e\}}
 \qquad (e\in E,\ i\in V).
\end{equation}
For each $i$ take any finite number of copies of $H_{\cdot i}$ and
$-H_{\cdot i}$, indexed by disjoint sets $P_i$ and $N_i$, respectively.
Their concatenation is $F$. We allow empty sets and require at least
one column in total. The corresponding entries of $\gamma$ are $+1$
and $-1$ because the entries of $3H$ are $1$ and $-2$.
Section~\ref{sec:minors} verifies the minor hypothesis.

For a point in the unit box define the masses
\[
 a_i=\sum_{j\in P_i}z_j,\qquad b_i=\sum_{j\in N_i}z_j,\qquad
 x_i=a_i-b_i.
\]
Write $A=\sum_i a_i$, $B=\sum_i b_i$ and $s=\sum_i x_i=A-B$.
Then $W=A+B=s+2B$. Since $(Fz)_{\{i,j\}}=s/3-x_i-x_j$,
the remaining feasibility conditions are
\begin{equation}\label{eq:slab}
 -1\le s-3(x_i+x_j)\le2 \qquad (i\ne j).
\end{equation}
For binary vectors the target congruence is $s\equiv2\pmod3$.

\begin{theorem}\label{thm:region}
Over all signed copies of~\eqref{eq:base} and all admissible prices
and points, the attainable pairs $(B,W)$ with $W>14$ are exactly
\begin{equation}\label{eq:triangle}
 14<W,\qquad W\le 14+2B,\qquad W<16-7B.
\end{equation}
Each such pair is attainable with three positive copies and one
negative copy of one type and two positive copies of each other type.
Moreover, every realization with $W>14$ uses at least $16$ columns.
At $16$ columns these multiplicities are forced up to relabelling.
\end{theorem}

The upper edges meet at the excluded point $(2/9,130/9)$. Thus the
least real and integer bounds in this family are $130/9$ and $15$,
respectively. Only the lower bound transfers to the full problem.

\section{The determinant condition}\label{sec:minors}

For $m\ge2$, let $H_m$ be the analogue of~\eqref{eq:base} on $m$
vertices, with the shift fixed at $1/3$. The following threshold
explains the choice of seven vertices.

\begin{proposition}\label{prop:det}
All square minors of $H_m$ have absolute value at most one if and
only if $m\le7$. The bound for $m\le7$ persists under signed column
repetition and adjoining the rows of the identity.
\end{proposition}

\begin{proof}
For $m\ge8$, choose columns $1,\ldots,7$ and rows
$\{i,8\}$ for $1\le i\le7$. The selected matrix is $J/3-I_7$,
where $J$ is the all-ones matrix. Its determinant has absolute value
$4/3$. For the other direction it suffices to treat $m=7$, since each
smaller matrix is a submatrix.

Fix a $k\times k$ submatrix of $H_7$, $k\ge1$. Up to an overall
sign it is $C-J/3$, where $C$ is the restriction of the unsigned
edge--vertex incidence matrix to the selected rows and columns.
Its rows have zero, one or two ones. We use the identity
\begin{equation}\label{eq:border}
  3\det(C-J/3)=
  \det\begin{pmatrix}C&\one\\ \one\tr&3\end{pmatrix},
\end{equation}
obtained by eliminating the last column. We describe the incidence
calculation in detail. The usual unsigned cycle determinant is also
discussed in \cite[Section~2.6]{Bapat}.

For any independent set of rows of $C$, draw the two-entry rows
as edges on the $k$ selected vertices and mark the vertex of each
one-entry row. Include isolated vertices. Each connected component
on $v$ vertices has at least $v-1$ edges and at most $v$ rows, counting
marks. Thus it is an unmarked tree, a tree with one mark, or an
unmarked unicyclic graph. In the last case the cycle must be odd,
since an even cycle gives an alternating dependence of the edge rows.

A marked tree gives a square block of absolute determinant one.
Successively remove leaves other than the marked vertex and expand
along their columns. The same argument for an unmarked tree, after
deleting any one vertex column, gives absolute determinant one.
An odd unicyclic component gives absolute determinant two, since
pruning the trees gives an odd cycle, whose two nonzero determinant
terms have the same sign. In a marked tree the equations $Cx=\one$
on its rows assign $1$ to the marked vertex and then alternate
between $1$ and $0$. On an odd unicyclic component they assign
$1/2$ everywhere.

\medskip\noindent\emph{Full rank.}
Suppose $C$ is nonsingular. All its components are square.
Let $c$ be the number of odd unicyclic components and put
$u=\one\tr C^{-1}\one$. By~\eqref{eq:border},
\begin{equation}\label{eq:full}
  \abs{\det(C-J/3)}=2^c\abs{1-u/3}.
\end{equation}
When $k=7$ there are no marks, so $u=7/2$ and $c\le2$.
When $k\le6$ and $c=0$, we have $0\le u\le6$.
For $k\le6$ and $c=1$, at least three vertices have value $1/2$,
giving $3/2\le u\le9/2$. Finally, $k\le6$ and $c=2$ force two
triangles and $u=3$. Each case gives a bound of one in~\eqref{eq:full}.

\medskip\noindent\emph{Rank one below full.}
Suppose $\operatorname{rank} C=k-1$. If $k=7$, every row has two
ones, so $\one=C(\one/2)$ and the rank cannot increase on subtracting
$J/3$. Assume $k\le6$. Choose $k-1$ independent rows $C_0$, leaving
one row $f$. Their graph has exactly one unmarked tree $T$, since
only such a component has one fewer row than vertices. Write $q=|T|$
and let $c$ count the odd unicyclic components of $C_0$.

Choose $v$ solving $C_0v=\one$ by the assignments above and set
$v_i=1/2$ throughout $T$. In~\eqref{eq:border} subtract the linear
combination of the first $k$ columns with coefficients $v_i$ from
the last column. Its entries on the rows of $C_0$ vanish. Expansion
along that column gives
\begin{equation}\label{eq:sing}
  3\abs{\det(C-J/3)}
    =\abs{1-fv}\,\abs{\det\binom{C_0}{\one\tr}}
    =\abs{1-fv}\,2^c\bigl|\,|T_+|-|T_-|\,\bigr|,
\end{equation}
where $T_+,T_-$ are the two parts of $T$. Indeed the bottom cofactor
is $\det C=0$. For the second equality, separate the square components
and expand the remaining tree block along its all-ones row.
The signed cofactors form a null vector of the tree incidence matrix.
Each has absolute value one, so the signs alternate across edges.

Now $0\le fv\le2$. For $q\le5$ the imbalance is at most
$\max\{1,q-2\}\le3$. If $c\ge1$, then $c=1$ and $q\le3$, so the
imbalance is at most one. The only remaining case is $q=k=6$.
Here $v=\one/2$ and $f$ cannot be zero, since just one vertex lies
outside the selected columns. Hence $\abs{1-fv}\le1/2$, and the
imbalance is at most four. The right side of~\eqref{eq:sing} is
therefore at most three in every case.

If $\operatorname{rank} C\le k-2$, the rank-one correction leaves
the determinant zero. This completes the proof for $H_7$.
A minor using two copies of the same column type vanishes, regardless
of signs. All other minors agree up to sign with a base minor.
Expansion along selected identity rows either gives zero or reduces
to such a minor, allowing the empty determinant.
\end{proof}

\section{A sixteen-dimensional construction}\label{sec:construction}

The positive columns alone permit weight $14$.
To exceed this value we add a cancelling pair. The next lemma
determines how cheaply we can price the positive copies.

\begin{lemma}\label{lem:geom}
Every point satisfying~\eqref{eq:slab} obeys
\begin{equation}\label{eq:floor}
  5x_i\ge s-4\quad(i\in V),\qquad s\le14.
\end{equation}
If the $x_i$ are nonnegative integers and $s\equiv2\pmod3$, then $s\ge8$.
\end{lemma}
\begin{proof}
Sum the six upper inequalities involving $i$. This gives
$6s-3(5x_i+s)\le12$, proving the first bound. Summing it over $i$
gives $5s\ge7s-28$. For the integral statement it suffices to rule
out $s=2$ and $s=5$. At $s=2$ the lower inequalities imply
$x_i+x_j\le1$ for every pair. The two units, even if placed at the
same vertex, lie in some pair, a contradiction. At $s=5$ the first
bound gives $x_i\ge1/5$ for all seven vertices. Integrality forces
$s\ge7$.
\end{proof}

Two kinds of targets will also control the upper bound. A single
negative copy gives $s=-1$ and row expressions in~\eqref{eq:slab}
equal to $-1$ or $2$. A selection of one positive copy of each type
and one further positive copy gives $s=8$ and again the row expressions
are $-1$ or $2$. Both totals are $2$ modulo three. These observations
hold for every selection of the indicated copies, whenever available.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take two positive copies of each type. At vertex $1$ add one further
positive copy and one negative copy. Put weight one on each of the
original fourteen coordinates and weight $t$ on each of the two new
coordinates, where $0\le t<2/9$. Then $x_i=2$ for all $i$, so
$s=14$ and every row of $Fz$ is $2/3$. The charged weight is
\begin{equation}\label{eq:witness}
 W=14+2t.
\end{equation}
Assign price $r/8$ to each positive copy and $r$ to the negative copy,
where
\[
 r=1+\frac{2-9t}{16}>1.
\]
Every target using the negative copy costs at least $r$. Every other
target uses at least eight positive copies by Lemma~\ref{lem:geom},
and also costs at least $r$. The real point has cost
\begin{equation}\label{eq:loss}
 Lz=r\left(\frac{14+t}{8}+t\right)
    =2-\frac{(2-9t)^2}{128}\le2.
\end{equation}
Proposition~\ref{prop:det} verifies the remaining matrix condition.
Letting $t$ increase to $2/9$ in~\eqref{eq:witness} proves the real
lower bound. Since $130/9>14$, every integer bound is at least $15$.
\end{proof}

For a single rational certificate take $t=1/5$. The full instance is
specified by~\eqref{eq:base} and Table~\ref{tab:sample}. The
negative coordinate alone is a target, so the minimum target price is
exactly $81/80$. Deleting the negative
coordinate would leave $s=14+1/5$, violating~\eqref{eq:floor}.

\begin{table}[ht]
\centering
\caption{An instance with $W=72/5$ and $Lz=6399/3200$. Prices and
weights are per coordinate.}\label{tab:sample}
\smallskip
\begin{tabular}{@{}lccc@{}}
\toprule
Columns & Number & Weight & Price \\
\midrule
Two copies of each $H_{\cdot i}$ & 14 & $1$ & $81/640$\\
One further $H_{\cdot 1}$ & 1 & $1/5$ & $81/640$\\
One $-H_{\cdot 1}$ & 1 & $1/5$ & $81/80$\\
\bottomrule
\end{tabular}
\end{table}

\section{The attainable region above fourteen}\label{sec:upper}

The example uses equal prices within each sign. For the converse, each
copy may have its own price. Write $C_+$ and $C_-$ for the total costs
of the positive and negative coordinates of $z$. A negative copy alone
is a target, so its price exceeds one. Hence
\begin{equation}\label{eq:negative}
 C_-\ge B,\qquad C_->B\quad\text{if }B>0.
\end{equation}
We need a lower bound on $C_+$ that accounts for the unit capacity of
each individual copy.

\begin{lemma}\label{lem:price}
Suppose the target exclusion in~\eqref{eq:gap} holds. If a real number
$u$ satisfies $1\le u\le\min_i a_i$ and $8u\le A$, then $C_+\ge u$.
\end{lemma}
\begin{proof}
Choose a cheapest positive copy of each type $i$, of price $c_i$,
and put $C=\sum_i c_i$ and $d=\max\{0,1-C\}$. Each unchosen positive
copy costs at least $d$, since adding it to the seven chosen copies
gives a target. We claim that the positive cost of type $i$ is at least
\begin{equation}\label{eq:local}
 u c_i+(a_i-u)d.
\end{equation}
If $c_i\ge d$, all copies cost at least $c_i$, and $a_i\ge u$ proves
the claim. If $c_i<d$, the chosen copy carries some weight $p_i\le1$.
The cost is at least $p_i c_i+(a_i-p_i)d$, which is bounded below
by~\eqref{eq:local} because $p_i\le u$. Summing yields
\[
 C_+\ge uC+(A-7u)d\ge u(C+d)\ge u.\qedhere
\]
\end{proof}

\begin{proof}[Proof of the inequalities in Theorem~\ref{thm:region}]
Suppose $W>14$. By Lemma~\ref{lem:geom}, $W=s+2B\le14+2B$, so $B>0$.
The budget and~\eqref{eq:negative} imply $B<2$. Thus $s=W-2B>10$,
$A=W-B>12$, and $a_i\ge x_i\ge(s-4)/5>1$ for every $i$.
We may apply Lemma~\ref{lem:price} with
\[
 u=\min\left\{\frac A8,\frac{s-4}{5}\right\}.
\]
The second term cannot be the minimum. Indeed, in that case
\[
 2\ge C_++C_->\frac{s-4}{5}+B
             =\frac{W-4+3B}{5}>2.
\]
Consequently $C_+\ge A/8$, so $A/8+B<2$. Substituting $A=W-B$
gives $W+7B<16$, as required.
\end{proof}

\begin{proof}[Realization of every pair in~\eqref{eq:triangle}]
Fix $(B,W)$ in the stated region. Then $0<B<2/7$.
Use the same sixteen columns as in Table~\ref{tab:sample}. Put
\[
 h=\frac{W-2B}{7},\qquad 0<h\le2.
\]
Give each of the original fourteen copies weight $h/2$ and the two
extra copies weight $B$ each. This is a point of the unit box with
$x_i=h$ for every $i$. The expression in~\eqref{eq:slab} is $7h-6h=h$,
and the total weight is $7h+2B=W$.

The strict inequality $W+7B<16$ permits a choice of
$1<r\le16/(W+7B)$. Price each positive copy at $r/8$ and the negative
one at $r$. As before, every target costs at least $r$. The real point
costs $r(W+7B)/8\le2$, proving admissibility.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (O) at (0,0);
\coordinate (T) at (7,2.8);
\coordinate (R) at (9,0);
\fill[sea!10] (O)--(T)--(R)--cycle;
\draw[black!45,densely dotted] (0,2.8)--(T)--(7,0);
\draw[->] (0,-.2)--(0,3.55) node[left] {$W$};
\draw[->] (-.22,0)--(10.25,0) node[right] {$B$};
\draw[ink,line width=1.1pt] (O)--(T) node[pos=.53,above,sloped] {$W=14+2B$};
\draw[sea,line width=1.05pt,dashed] (T)--(R) node[pos=.5,above,sloped] {$W=16-7B$};
\draw[white,line width=1.6pt] (O)--(R);
\draw[sea,line width=1.05pt,dashed] (O)--(R);
\foreach \p in {O,T,R} \draw[ink,fill=white,line width=.9pt] (\p) circle (2.1pt);
\node[left] at (-.04,0) {$14$};
\node[left] at (0,2.8) {$130/9$};
\node[below] at (0,-.04) {$0$};
\node[below] at (7,-.04) {$2/9$};
\node[below] at (9,-.04) {$2/7$};
\fill[ink] (6.3,2.52) circle (1.9pt);
\draw[ink,thin] (6.3,2.52)--(5.62,3.35) node[left] {Table~\ref{tab:sample}};
\end{tikzpicture}
\caption{Attainable pairs with $W>14$. The solid edge is included
except at its endpoints. Both dashed edges and all three vertices
are excluded. The marked point is $(1/5,72/5)$.}
\label{fig:triangle}
\end{figure}

The slopes in Figure~\ref{fig:triangle} have different origins.
At fixed net mass, one unit of cancellation adds two units of weight.
At fixed budget, one unit of negative mass costs at least as much as
eight positive units at the limiting prices, a net loss of seven.
Combining the two inequalities eliminates $B$ directly,
\begin{equation}\label{eq:bound}
 9W=7(W-2B)+2(W+7B)<7\cdot14+2\cdot16=130.
\end{equation}

\subsection{Minimum dimension and multiplicities}

\begin{proof}[Proof of the multiplicity assertion in Theorem~\ref{thm:region}]
It suffices to consider an instance with $W>14$ and at most sixteen
columns. As above, $B>0$ and every $a_i>1$. Hence each type requires at
least two positive copies, leaving room for at most two negative copies.

Suppose that every type with a negative copy has only two positive
copies. For each such type, $a_i\le2$. Lemma~\ref{lem:geom} implies
\[
 5b_i=5(a_i-x_i)\le 10-(s-4)=14-W+2B<2B.
\]
There are at most two such types. Summation gives $5B<4B$, which
is impossible. Thus some type carries both a third positive copy and
a negative copy. These use both remaining coordinates. This proves
the lower bound on dimension and fixes all multiplicities.
\end{proof}

\subsection{Near the supremum}

The row inequalities also control how a sequence can approach the
supremum, even when its number of columns varies.

\begin{corollary}\label{cor:stable}
For an admissible point with $W>14$, put $\varepsilon=130/9-W$.
Then
\[
 \frac29-\frac{\varepsilon}{2}\le B<
 \frac29+\frac{\varepsilon}{7},\qquad
 \max_{i\in V}|x_i-2|\le\frac{14-s}{5}<\frac{9\varepsilon}{35}.
\]
\end{corollary}
\begin{proof}
The bounds on $B$ are~\eqref{eq:triangle} rearranged. Set
$\delta=14-s=14-W+2B$. Then $0\le\delta<9\varepsilon/7$.
By~\eqref{eq:floor}, each $x_i\ge2-\delta/5$. Subtracting the
six other lower bounds from $s=14-\delta$ gives
$x_i\le2+\delta/5$.
\end{proof}

\subsection{An explicit trimodular integer program}\label{sec:original}

The orthant example can be written directly in integral coordinates.
Order the columns of Table~\ref{tab:sample} with a positive column
first, and let $g_j\in\{1,-1\}$ represent the charge of column $j$.
Set $b=e_1$ and take the integer matrix $U$ with columns
\[
 U_{\cdot 1}=3e_1,\qquad U_{\cdot j}=e_j-g_j e_1\quad(2\le j\le16).
\]
Then $\det U=3$ and $U\Z^{16}=\{v\in\Z^{16}:gv\equiv0\pmod3\}$.
Indeed every column belongs to the kernel, and both lattices have
index three. In particular $FU$ is integral, since the rows of $3F$
reduce to $g$. Consider
\[
 \min_{u\in\Z^{16}} L(Uu-b)\quad\text{subject to}\quad
 b\le Uu\le b+\one,\qquad
 Fb-\tfrac13\one\le FUu\le Fb+\tfrac23\one .
\]
Both endpoints of the second interval are integral because
$3Fb\equiv\one\pmod3$. Every maximal minor of the constraint
matrix, up to row signs, factors as $\det U$ times a maximal minor of
the stack of $I_{16}$ and $F$. Thus $\Delta=3$, with equality witnessed
by $U$. Under $y=Uu-b$ the integer feasible points correspond exactly
to the targets, since $gb=1$. The relaxation has minimum zero at
$u=e_1/3$, and the integer minimum is $81/80$. The point of weight
$72/5$ corresponds to the distinct feasible point $U^{-1}(b+z)$
of the relaxation.

\section{Formal verification and reproducibility}\label{sec:lean}

The ancillary Lean~4 project models integer choices as subsets of
the available copies. In the namespace \texttt{Seven}, the declarations
\texttt{real\_bound\_iff}, \texttt{strict\_bound} and
\texttt{integer\_bound\_iff} give the sharp bounds for this grouped model.
The formal proof applies Lemma~\ref{lem:price} at $u=1$ and then at
$u=A/8$ under a putative violation. The declarations
\texttt{minimum\_size} and \texttt{rigidity} establish the dimension and
multiplicity results. The full region~\eqref{eq:triangle},
Corollary~\ref{cor:stable} and Section~\ref{sec:original} are proved
here on paper.

The formal proof of the minor bound fixes the columns by symmetry
and checks the $198\,439$ nonempty row choices across the seven orders.
It verifies the cofactor recurrence for $3H$ against Mathlib's determinant.
The finite check uses \texttt{native\_decide}, so the matrix result also
relies on Lean's native evaluation mechanism. The grouped bounds and
rigidity proof have no such dependency.

The declaration \texttt{Mat.transfer} constructs the orthant instance,
using both orders of each pair and thus duplicating rows.
The standalone result \texttt{Mat.orthant\_integer\_lower} applies to
\cite[Theorem~1.3]{BK} by the coordinate-ray observation in Section~1.1.
Run \texttt{lake build} in the ancillary directory. Running
\texttt{lake env lean Audit.lean} prints the axiom dependencies. An independent exact
check in \texttt{check.py} enumerates all $2^{16}$ binary vectors in
Table~\ref{tab:sample} and finds $1\,413$ targets. The least of their costs is $81/80$.

\section{The remaining question}

Does $W\le15$ hold for arbitrary admissible $F$ when $D=I$ and every
coordinate is charged? Lemma~\ref{lem:price} exploits the fact that
any extra positive copy completes a selection of seven representatives
to a target. Extending the argument would require a substitute for
this property. The optimal universal constant in
\cite[Theorem~1.3]{BK} remains open.

\paragraph{Disclosure.}
OpenAI's ChatGPT assisted in developing the construction and proofs,
writing the Lean formalization and preparing the manuscript.

\end{document}